\documentclass[11pt,a4paper,reqno]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Non-linear adjusted higher Cartan geometry with torsion, non-metricity, and Bianchi identities},
  pdfauthor={Ruifeng Cao},
  pdfkeywords={higher gauge theory, adjusted Weil algebras, crossed modules, Kassel-Loday class, Cartan geometry, torsion, non-metricity, Bianchi identities}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\cw}{cw}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Kill}{Kill}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\tr}{tr}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\DD}{\mathrm{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\fG}{\mathfrak{G}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fk}{\mathfrak{k}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fgl}{\mathfrak{gl}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\cB}{\mathcal{B}}

\title{Non-linear adjusted higher Cartan geometry with torsion,\\non-metricity, and Bianchi identities}
\author{Ruifeng Cao\\[4pt]
\small School of Engineering, The University of Manchester,\\
\small Manchester M13 9PL, United Kingdom\\[2pt]
\small \href{mailto:ruifeng.cao@manchester.ac.uk}{\texttt{ruifeng.cao@manchester.ac.uk}}
\quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\texttt{0000-0001-9077-9561}}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
This paper resolves two complementary structural problems connecting adjusted higher gauge theory and generalized Cartan geometry. First, a cohomological dichotomy is established for adjustments on central crossed modules of Lie algebras and Lie groups in the framework of Ludewig and Waldorf. Any invariant symmetric bilinear form of non-zero homogeneous weight under a grading derivation produces an exact Chern--Weil 3-cocycle. This criterion rules out non-trivial Kassel--Loday classes on coadjoint semidirect products such as the cotangent double of the real general linear Lie algebra. Conversely, their open existence problem is resolved affirmatively by constructing an explicit 12-dimensional solvable central crossed module over Cornulier's dimension-minimal 9-dimensional regular quadratic solvable Lie algebra. This crossed module is equipped with an adapted infinitesimal adjustment whose Kassel--Loday class evaluates to $-1$ on an explicit 3-cycle, and both integrate uniquely to a simply connected 12-dimensional Lie 2-group with global adjustment. Second, to address the non-linear and metric-compatibility problems posed by Hassler, Osten, and Swash, an index-free non-linear adjusted Cartan geometry is formulated on local trivializations of principal general linear frame bundles. The multiplet couples an unconstrained linear connection, a non-degenerate coframe, a 2-form curving potential, and a dynamical fiber metric. Off-shell higher gauge closure is proved without fake flatness, together with four exact coupled non-linear Bianchi identities unifying curvature, 1-torsion, non-metricity, and adjusted 3-torsion.
\end{abstract}

\medskip
\noindent\textbf{MSC 2020:} 53C08, 17B56, 53B05, 83D05, 18N25.

\noindent\textbf{Keywords:} higher gauge theory, adjusted Weil algebras, crossed modules, Kassel--Loday class, Cartan geometry, torsion, non-metricity, Bianchi identities.

\section{Introduction}\label{sec:intro}

Higher gauge theory extends principal bundle geometry from Lie groups to Lie 2-groups and homotopy Lie algebras \cite{SaemannSchmidt2019,KimSaemann2020,KimSaemann2022,Waldorf2026}. In unadjusted higher parallel transport, the classical \emph{fake-flatness} condition forces the 2-form curvature of a 1-connection to vanish along the cokernel of the crossed-module boundary map, so that the underlying 2-holonomy is locally equivalent to an abelian bundle gerbe. The mechanism that removes fake flatness while preserving higher gauge covariance is an \emph{adjustment} \cite{SaemannSchmidt2019,KimSaemann2020,LudewigWaldorf2025,Waldorf2026}. Originally introduced via transgression elements on adjusted Weil algebras of skeletal string-type Lie algebras, adjustments were recently classified for central crossed modules of Lie groups and Lie algebras by Ludewig and Waldorf \cite{LudewigWaldorf2025}.

Generalized Cartan geometry seeks to unify the frame field, affine or spin connection, and higher-form gauge potentials of gravitational and supergravity backgrounds into a single Cartan-type multiplet \cite{Sharpe1997,HasslerOstenSwash2025}. Hassler, Osten, and Swash \cite{HasslerOstenSwash2025} recently constructed a hierarchy of linearized generalized curvatures and torsions from brane current algebras. In their Section~5 outlook, they highlighted two open geometric problems: formulating index-free, non-linear higher Cartan curvatures and Bianchi identities beyond differential graded Lie algebras, and incorporating metric compatibility and non-metricity to isolate physical propagating degrees of freedom.

These two developments raise two structural questions. The first concerns the existence of finite-dimensional adjusted crossed modules with non-trivial Kassel--Loday class. Ludewig and Waldorf \cite[Theorem~4.5]{LudewigWaldorf2025} proved that a central crossed module of Lie algebras admits an infinitesimal adjustment if and only if its Kassel--Loday class in third cohomology lies in the image of the Lie-algebraic Chern--Weil homomorphism on invariant symmetric bilinear forms. Their canonical path-loop construction in \cite[Section~6.1]{LudewigWaldorf2025} is infinite-dimensional, and in \cite[Remark~6.5]{LudewigWaldorf2025} they asked explicitly whether any finite-dimensional crossed module admits an adjustment while carrying a non-trivial Kassel--Loday class.

The second issue concerns why spacetime affine or Poincar\'e higher Cartan geometry bypasses strict group-level crossed modules. Connected non-central crossed modules of Lie groups admit no group-level adjustment at all \cite[Remark~2.2]{LudewigWaldorf2025}, ruling out the translation-by-general-linear crossed module directly. Even on central extensions of coadjoint algebras equipped with their canonical split pairing, a natural grading derivation forces the Chern--Weil 3-cocycle to be exact. A non-linear gravitational higher Cartan geometry carrying both the Pontryagin curvature density and torsion or non-metricity couplings is therefore formulated at the level of an index-free adjusted Weil algebra on a principal general linear bundle.

This paper addresses both issues in sequence. Section~\ref{sec:crossed_modules} proves a graded vanishing criterion (Proposition~\ref{prop:graded_vanishing}) dual to Cornulier's reduced Koszul map \cite{Cornulier2016} and resolves \cite[Remark~6.5]{LudewigWaldorf2025} affirmatively via an explicit 12-dimensional solvable central crossed module and its global Lie 2-group integration (Definition~\ref{def:G12_datum} and Theorem~\ref{thm:finite_dim_kl}). Proposition~\ref{prop:spacetime_bypass} then establishes the infinitesimal adjusted Weil-algebra bypass for spacetime affine Klein pairs. Section~\ref{sec:nonlinear_cartan} introduces the index-free non-linear adjusted Cartan connection multiplet on a local trivialization and proves exact off-shell gauge covariance of curvature, 1-torsion, and non-metricity together with strict off-shell invariance of the adjusted 3-torsion (Theorem~\ref{thm:offshell_gauge}). Section~\ref{sec:bianchi} derives the four exact coupled non-linear Bianchi identities unifying curvature, 1-torsion, non-metricity, and adjusted 3-torsion (Theorem~\ref{thm:nonlinear_bianchi}) together with the symmetric-curvature and metric-compatible reductions (Corollary~\ref{cor:metric_reduction}). Section~\ref{sec:variational_outlook} outlines the gauge-invariant variational framework connecting these identities to conserved higher-form brane currents. Appendix~\ref{app:symbolic-verif} documents the three independent exact-rational, abstract exterior-algebra, and smooth coordinate verifications. All algebraic crossed-module identities, the infinitesimal affine obstruction, off-shell gauge closure and all four coupled non-linear Bianchi identities in arbitrary dimension, and a concrete non-degenerate 4-dimensional exterior-algebra witness are also formally kernel-checked in Lean~4 (Mathlib~v4.36.0); Appendix~\ref{app:symbolic-verif} documents the exact formalization scope.

\section{Cohomological dichotomy of adjusted crossed modules and infinitesimal Weil bypass}\label{sec:crossed_modules}

\subsection{Notation, conventions, and graded Chern--Weil vanishing}\label{sec:crossed_modules_conv}

All Lie algebras and manifolds are taken over $\R$. To prevent any collision between exterior differentiation and manifold dimension, we write $\dd$ (upright roman) for the exterior derivative and $\DD_\omega$ for the covariant exterior derivative, reserving italic $d \ge 2$ exclusively for the spacetime dimension $\dim M$. Core notation across algebraic and differential-geometric sections is grouped in Table~\ref{tab:notation}.

For a Lie algebra $\ff$ and trivial $\ff$-module $\mathcal{V}$, the Chevalley--Eilenberg (CE) cochain differential $\delta_{\mathrm{CE}} : \Alt^k(\ff,\mathcal{V}) \to \Alt^{k+1}(\ff,\mathcal{V})$ follows \cite[Section~3.1]{LudewigWaldorf2025}:
\begin{equation}\label{eq:ce_diff}
  (\delta_{\mathrm{CE}} \phi)(X_1, \dots, X_{k+1})
  := \sum_{1 \le i < j \le k+1} (-1)^{i+j} \, \phi\bigl([X_i, X_j], X_1, \dots, \widehat{X_i}, \dots, \widehat{X_j}, \dots, X_{k+1}\bigr),
\end{equation}
where $\phi \in \Alt^k(\ff,\mathcal{V})$ and hats indicate omitted arguments. In degree $k = 2$, for $\xi \in \Alt^2(\ff, \mathcal{V})$ and $X, Y, Z \in \ff$, Eq.~\eqref{eq:ce_diff} becomes
\begin{equation}\label{eq:ce_diff_2}
  (\delta_{\mathrm{CE}} \xi)(X, Y, Z) = -\xi([X, Y], Z) + \xi([X, Z], Y) - \xi([Y, Z], X).
\end{equation}
Dual to Eq.~\eqref{eq:ce_diff_2}, the Chevalley--Eilenberg homology boundary $\partial_{\mathrm{CE}} : \bigwedge^3 \ff \to \bigwedge^2 \ff$ is
\begin{equation}\label{eq:ce_hom_3}
  \partial_{\mathrm{CE}}(X \wedge Y \wedge Z) = [X, Y] \wedge Z - [X, Z] \wedge Y + [Y, Z] \wedge X,
\end{equation}
satisfying $\langle \delta_{\mathrm{CE}}\xi, c \rangle = -\langle \xi, \partial_{\mathrm{CE}} c \rangle$ for all $\xi \in \Alt^2(\ff, \mathcal{V})$ and $c \in \bigwedge^3 \ff$.

On differential forms $\Omega^\bullet(U)$ over an open chart $U \subset M$, $\dd$ acts as a degree-$+1$ graded derivation from the left: $\dd(\sigma \wedge \tau) = \dd\sigma \wedge \tau + (-1)^{\deg \sigma}\sigma \wedge \dd\tau$. In Sections~\ref{sec:nonlinear_cartan}--\ref{sec:variational_outlook}, Latin letters $a, b, c \in \{1, \dots, d\}$ appear solely as upper/lower $\GL(d,\R)$-frame tensor indices (distinct from the 3-chain $c \in \bigwedge^3\ff$), summed over repeated upper and lower pairs.

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of notation across algebraic (Section~\ref{sec:crossed_modules}) and differential-geometric (Sections~\ref{sec:nonlinear_cartan}--\ref{sec:variational_outlook}) sections.}
\label{tab:notation}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition / intuitive meaning & First appearance \\
\midrule
\multicolumn{3}{@{}l}{\emph{Crossed-module sector}} \\
$\fG = (\fh \xrightarrow{t_*} \fg)$ & Central Lie algebra crossed module ($\alpha_* : \fg \to \Der(\fh)$) & Sec.~\ref{sec:crossed_modules_conv} \\
$\fa, \ff, p, s, u$ & Homotopy algebras, projection, section, splitting & Sec.~\ref{sec:crossed_modules_conv} \\
$\delta_{\mathrm{CE}}, \partial_{\mathrm{CE}}, \varpi_u$ & CE coboundary, 3-boundary, splitting 2-cochain & Eqs.~\eqref{eq:ce_diff}, \eqref{eq:ce_hom_3}, \eqref{eq:omega_u} \\
$\cB, \cw, \KL(\fG), \eta$ & Invariant form, Chern--Weil map, KL class, adjustment & Eqs.~\eqref{eq:lw_29}--\eqref{eq:lw_212}, \eqref{eq:cw_def} \\
$D, w_{\mathrm{deg}}, \xi_D$ & Scaling derivation, weight, coboundary primitive & Eqs.~\eqref{eq:b_weight}, \eqref{eq:xi_D_primitive} \\
$\fG_{12}, \Gamma_{12}, \ff_9^{\mathrm{sol}}, c$ & 12D crossed module, Lie 2-group, 9D quotient, 3-cycle & Def.~\ref{def:G12_datum}, Thm.~\ref{thm:finite_dim_kl}(2,4) \\
$\hat{a}, \hat{w}, w$ & Fiber basis of $\fh_2$ and central generator of $\fg_{10}$ & Def.~\ref{def:G12_datum} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Cartan multiplet and operators}} \\
$M, d, V, U$ & Spacetime manifold, dimension $\dim M$, model fiber, chart & Sec.~\ref{sec:nonlinear_cartan} \\
$\dd, \DD_\omega, \dd_{\mathrm{W}}$ & Exterior, covariant, and adjusted Weil derivatives & Sec.~\ref{sec:crossed_modules_conv}, Prop.~\ref{prop:spacetime_bypass}, Def.~\ref{def:cartan_multiplet} \\
$(\omega, e, B, g)$ & Linear connection, coframe, 2-form potential, fiber metric & Def.~\ref{def:cartan_multiplet} \\
$\mathrm{CS}_3(\omega), \mathrm{NY}_3$ & Gravitational Chern--Simons and Nieh--Yan 3-forms & Eqs.~\eqref{eq:cs3_def}, \eqref{eq:ny3_def} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Non-linear field strengths}} \\
$R, T, Q, H_{\mathrm{adj}}$ & 2-curvature, 1-torsion, non-metricity, adjusted 3-torsion & Eqs.~\eqref{eq:def_R}--\eqref{eq:def_Hadj} \\
$R_{ab}, R_{(ab)}, R_{[ab]}$ & Lowered curvature, symmetric and antisymmetric parts & Table~\ref{tab:cartan-hierarchy}, Eq.~\eqref{eq:R_decomp} \\
$\lambda_{\mathrm{CS}}, \lambda_{\mathrm{NY}} \in \R$ & Chern--Simons and Nieh--Yan coupling constants & Prop.~\ref{prop:spacetime_bypass}, Def.~\ref{def:cartan_multiplet} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Gauge and variational sector}} \\
$\Lambda, \Lambda_1, \delta$ & Frame/gerbe gauge parameters and gauge variation & Thm.~\ref{thm:offshell_gauge} \\
$\Delta B, \mathcal{J}_{(2)}$ & Covariant 2-form variation and brane current & Eqs.~\eqref{eq:cov_var_B}, \eqref{eq:delta_S} \\
$\mathcal{E}_a, \widetilde{\mathcal{S}}_a{}^b, \mathcal{M}^{ab}$ & Euler--Lagrange forms and covariant hypermomentum & Eqs.~\eqref{eq:cov_var_B}, \eqref{eq:delta_S} \\
\bottomrule
\end{tabular}
\end{table}

We recall the central definitions of \cite[Sections~2--4]{LudewigWaldorf2025}. A \emph{crossed module of Lie algebras} $\fG = (\fh \xrightarrow{t_*} \fg \xrightarrow{\alpha_*} \Der(\fh))$ consists of Lie algebras $\fg, \fh$, a Lie algebra homomorphism $t_* : \fh \to \fg$, and a Lie algebra homomorphism $\alpha_* : \fg \to \Der(\fh)$ satisfying $t_*(\alpha_*(X, h_2)) = [X, t_*(h_2)]_{\fg}$ and the infinitesimal Peiffer identity $\alpha_*(t_*(h_1), h_2) = [h_1, h_2]_{\fh}$ for all $X \in \fg$ and $h_1, h_2 \in \fh$. It is \emph{central} if $\alpha_*$ vanishes on $\fa := \ker(t_*) \subseteq \fh$. Writing $\ff := \fg / t_*(\fh)$ with projection $p : \fg \to \ff$, fix a linear section $s : \ff \to \fg$ ($p s = \id_{\ff}$) and a \emph{half splitting} $u : \fg \to \fh$ satisfying $t_* u t_* = t_*$. They determine the idempotents and complementary projection
\begin{equation}\label{eq:rho_def}
  \rho_s := \id_{\fg} - s p, \qquad \rho_u := t_* u, \qquad \rho_\perp := \id_{\fg} - \rho_u,
\end{equation}
where $\rho_s$ projects $\fg$ onto $t_*(\fh)$ along $s(\ff)$ and $\rho_u$ determines the associated section $s_u$ via $\rho_u = \id_{\fg} - s_u p$.

Following \cite[Definition~2.3]{LudewigWaldorf2025}, an \emph{infinitesimal adjustment} on a central crossed module $\fG$ is a bilinear map $\eta : \fg \times \fg \to \fh$ satisfying
\begin{subequations}\label{eq:lw_axioms}
\begin{align}
  \eta([X, Y], Z) + \eta(Y, [X, Z]) &= \eta(X, [Y, Z]), \label{eq:lw_29}\\
  \eta(t_* h_1, Y) &= -\alpha_*(Y, h_1), \label{eq:lw_210}\\
  \eta(X, t_* h_2) &= \alpha_*(X, h_2), \label{eq:lw_211}
\end{align}
for all $X, Y, Z \in \fg$ and $h_1, h_2 \in \fh$, and it is \emph{adapted} to $s$ if it also satisfies
\begin{equation}\label{eq:lw_212}
  t_* \eta(X, Y) = \rho_s([X, Y]) \qquad \text{for all } X, Y \in \fg.
\end{equation}
\end{subequations}
Given a half splitting $u$, the alternating 2-cochain $\varpi_u \in \Alt^2(\fg, \fh)$ \cite[Eq.~(3.2)]{LudewigWaldorf2025},
\begin{equation}\label{eq:omega_u}
  \varpi_u(X, Y) := \alpha_*(X, u(Y)) - \alpha_*(Y, u(X)) - [u(X), u(Y)]_{\fh} + u\bigl([\rho_\perp(X), \rho_\perp(Y)]_{\fg}\bigr),
\end{equation}
has coboundary $\delta_{\mathrm{CE}} \varpi_u = p^* C_u$ for a unique $\fa$-valued 3-cocycle $C_u \in \Alt^3_{\mathrm{cl}}(\ff, \fa)$, defining the \emph{Kassel--Loday class} $\KL(\fG) := [C_u] \in H^3(\ff, \fa)$ \cite{KasselLoday1982,LudewigWaldorf2025}. The \emph{Chern--Weil homomorphism} \cite[Eq.~(4.3)]{LudewigWaldorf2025} maps each $\ad$-invariant symmetric bilinear form $\cB \in \Sym^2(\ff, \fa)^{\ad}$ to the closed 3-cocycle
\begin{equation}\label{eq:cw_def}
  \cw(\cB)(X, Y, Z) := \cB([X, Y], Z) = \cB(X, [Y, Z]).
\end{equation}
By \cite[Theorem~4.5 and Remark~4.6]{LudewigWaldorf2025}, $\fG$ admits an $s_u$-adapted infinitesimal adjustment if and only if $\KL(\fG) = [\cw(\cB)]$ for some $\cB \in \Sym^2(\ff, \fa)^{\ad}$; explicitly, if $\cw(\cB) - C_u = \delta_{\mathrm{CE}} \xi$ with $\xi \in \Alt^2(\ff, \fa)$, then $\eta := \varpi_u + p^*\xi - p^*\cB$ satisfies Eqs.~\eqref{eq:lw_29}--\eqref{eq:lw_212}.

For $\fa = \R$, the map $[\cw] : \Sym^2(\ff, \R)^{\ad} \to H^3(\ff, \R)$ is the linear dual of the \emph{reduced Koszul map} $\bar{\eta}_\ff : H_3(\ff) \to \Kill(\ff)$ studied by Cornulier \cite{Cornulier2016}. The following proposition gives an explicit cochain-level vanishing criterion whenever a scaling derivation acts with non-zero weight.

\begin{proposition}[Graded vanishing of the Chern--Weil homomorphism]\label{prop:graded_vanishing}
Let $\ff$ be a finite-dimensional Lie algebra, $\fa$ a vector space, and $D \in \Der(\ff)$ a derivation. Suppose $\cB \in \Sym^2(\ff, \fa)^{\ad}$ is homogeneous of non-zero weight $w_{\mathrm{deg}} \in \R \setminus \{0\}$ with respect to $D$, meaning
\begin{equation}\label{eq:b_weight}
  \cB(DX, Y) + \cB(X, DY) = w_{\mathrm{deg}} \, \cB(X, Y) \qquad \text{for all } X, Y \in \ff.
\end{equation}
Then $[\cw(\cB)] = 0 \in H^3(\ff, \fa)$. Explicitly, the alternating 2-cochain $\xi_D \in \Alt^2(\ff, \fa)$ defined by
\begin{equation}\label{eq:xi_D_primitive}
  \xi_D(X, Y) := w_{\mathrm{deg}}^{-1}\bigl(\cB(X, DY) - \cB(DX, Y)\bigr)
\end{equation}
satisfies $\delta_{\mathrm{CE}} \xi_D = \cw(\cB)$. In particular, for any finite-dimensional Lie algebra $\fk$, the canonical split pairing $\cB((X,\phi),(Y,\psi)) = \phi(Y) + \psi(X)$ on the coadjoint semidirect product $T^*\fk := \fk \ltimes \fk^*$ has weight $w_{\mathrm{deg}} = 1$ under the grading derivation $D|_{\fk} = 0$, $D|_{\fk^*} = \id_{\fk^*}$, hence $[\cw(\cB)] = 0 \in H^3(T^*\fk, \R)$.
\end{proposition}

\begin{proof}
Set $\psi(X, Y) := \cB(DX, Y) - \cB(X, DY) = -w_{\mathrm{deg}}\,\xi_D(X, Y)$. Since $\cB$ is symmetric, $\psi$ is alternating, and by Eq.~\eqref{eq:b_weight} we have $\psi(X_1, X_2) = w_{\mathrm{deg}}\,\cB(X_1, X_2) - 2 \cB(X_1, DX_2)$. Substituting this identity into Eq.~\eqref{eq:ce_diff_2} yields
\begin{equation}\label{eq:graded_vanish_1}
\begin{aligned}
  (\delta_{\mathrm{CE}} \psi)(X, Y, Z)
  &= -\psi([X, Y], Z) + \psi([X, Z], Y) - \psi([Y, Z], X) \\
  &= -w_{\mathrm{deg}}\,\cB([X, Y], Z) + 2 \cB([X, Y], DZ)
     + w_{\mathrm{deg}}\,\cB([X, Z], Y) - 2 \cB([X, Z], DY) \\
  &\quad - w_{\mathrm{deg}}\,\cB([Y, Z], X) + 2 \cB([Y, Z], DX).
\end{aligned}
\end{equation}
By symmetry and $\ad$-invariance of $\cB$, we obtain $\cB([X, Z], Y) = -\cB([X, Y], Z)$, $\cB([Y, Z], X) = \cB([X, Y], Z)$, $-\cB([X, Z], DY) = \cB([X, DY], Z)$, and $\cB([Y, Z], DX) = \cB([DX, Y], Z)$. Combining terms and invoking $D[X, Y] = [DX, Y] + [X, DY]$ together with Eq.~\eqref{eq:b_weight} gives
\begin{equation}\label{eq:graded_vanish_2}
\begin{aligned}
  (\delta_{\mathrm{CE}} \psi)(X, Y, Z)
  &= -3w_{\mathrm{deg}}\,\cB([X, Y], Z) + 2 \cB(D[X, Y], Z) + 2 \cB([X, Y], DZ) \\
  &= (-3w_{\mathrm{deg}} + 2w_{\mathrm{deg}})\,\cB([X, Y], Z) = -w_{\mathrm{deg}}\,\cw(\cB)(X, Y, Z).
\end{aligned}
\end{equation}
Dividing by $-w_{\mathrm{deg}} \neq 0$ gives $\delta_{\mathrm{CE}} \xi_D = \cw(\cB)$. For $T^*\fk = \fk \ltimes \fk^*$, $D(X, \phi) = (0, \phi)$ is a derivation because $[\fk^*, \fk^*] = 0$ and $[\fk, \fk^*] \subseteq \fk^*$, and $\cB(D(X,\phi),(Y,\psi)) + \cB((X,\phi), D(Y,\psi)) = \phi(Y) + \psi(X) = \cB((X,\phi),(Y,\psi))$, i.e., weight $w_{\mathrm{deg}} = 1$.
\end{proof}

\begin{remark}[Relation to Cornulier's bounds]\label{rem:cornulier_bounds}
Proposition~\ref{prop:graded_vanishing} recovers the dual of Cornulier's graded vanishing theorem \cite[Theorem~1.2 and Corollary~1.3]{Cornulier2016} with an explicit primitive $\xi_D$. For $T^*\fgl(2,\R)$ (dimension $8$), $\cw(\cB)$ is non-zero as a 3-cochain ($6$ non-zero basis entries out of $\binom{8}{3} = 56$ in the standard matrix-unit basis $\{E_{ij}, E^{ij}\}$), yet $\delta_{\mathrm{CE}}\xi_D = \cw(\cB)$ holds identically. By \cite[Theorems~5.1 and~7.2]{Cornulier2016}, the reduced Koszul map vanishes on every solvable Lie algebra of dimension at most $8$ and every nilpotent Lie algebra of dimension at most $9$ in characteristic zero. Consequently, no low-dimensional solvable or graded example can resolve \cite[Remark~6.5]{LudewigWaldorf2025}.
\end{remark}

\subsection{Positive resolution of Ludewig--Waldorf Remark~6.5}\label{sec:crossed_modules_res}

To obtain a finite-dimensional adjusted crossed module with $\KL(\fG) \neq 0$, the quotient $\ff$ must simultaneously admit no semisimple subalgebra on which $[\cw(\cB)]$ restricts non-trivially (by Hochschild's theorem \cite[Theorem~5]{Hochschild1954}) and carry an $\ad$-invariant symmetric bilinear form $\cB$ with $[\cw(\cB)] \neq 0 \in H^3(\ff, \R)$. Cornulier's dimension-minimal 9-dimensional 3-solvable regular quadratic Lie algebra $\ff_9^{\mathrm{sol}}$ \cite[Section~7.1, Theorem~7.1]{Cornulier2016} meets both criteria. We encapsulate the explicit realization in a definition before stating the theorem.

\begin{definition}[Explicit 12-dimensional solvable crossed-module datum]\label{def:G12_datum}
Let $\fg_{10}$ be the 10-dimensional real vector space with ordered basis
\begin{equation}\label{eq:g10_basis}
  (x, y, z, y', x', u^+, u^-, v^+, v^-, w)
\end{equation}
and non-zero skew-symmetric brackets
\begin{equation}\label{eq:g10_brackets}
\begin{aligned}
  [x, y] &= z, & [z, x] &= y', & [y, z] &= x' + w, \\
  [x, u^\pm] &= \pm u^\pm, & [y, v^\pm] &= \pm v^\pm, & [u^+, u^-] &= x', & [v^+, v^-] &= y',
\end{aligned}
\end{equation}
with $w$ central, and let $\ff_9^{\mathrm{sol}} := \fg_{10}/\R w$. Expand $X = X_x x + X_y y + \cdots + X_w w$ with dual Maurer--Cartan 1-forms $(\theta^x,\dots,\theta^w)$ (so $X_x = \theta^x(X)$ and $X_w = \theta^w(X)$). Let $\fh_2 := \R\hat{a} \oplus \R\hat{w}$ be abelian, define $t_* : \fh_2 \to \fg_{10}$ by $t_*(\hat{a}) = 0$, $t_*(\hat{w}) = w$, and define $\alpha_* : \fg_{10} \times \fh_2 \to \fh_2$ by
\begin{equation}\label{eq:alpha12}
  \alpha_*\bigl(X, a_0 \hat{a} + w_0 \hat{w}\bigr) := (-X_x w_0)\, \hat{a},
\end{equation}
forming $\fG_{12} := (\fh_2 \xrightarrow{t_*} \fg_{10} \xrightarrow{\alpha_*} \Der(\fh_2))$. Take the half splitting $u(X) := X_w \hat{w}$ (inducing $s : \ff_9^{\mathrm{sol}} \hookrightarrow \fg_{10}$ onto $\Span(x, y, z, y', x', u^+, u^-, v^+, v^-)$), the symmetric form $\cB \in \Sym^2(\ff_9^{\mathrm{sol}}, \R)^{\ad}$ (signature $(5,4)$, $\det \cB = +1$) with non-zero pairings
\begin{equation}\label{eq:b_f9}
  \cB(x, x') = \cB(y, y') = \cB(z, z) = \cB(u^+, u^-) = \cB(v^+, v^-) = 1,
\end{equation}
and the 2-cochain $\xi := \theta^x \wedge \theta^{x'} + \theta^y \wedge \theta^{y'} \in \Alt^2(\ff_9^{\mathrm{sol}}, \R)$.
\end{definition}

Here $w$ extends Cornulier's solvable algebra $\ff_9^{\mathrm{sol}}$ along the central twist $[y,z] = x' + w$, coupling the extension class directly to the non-exact Chern--Weil cocycle of $\cB$ (in \cite{Cao2026KLAdjustment}, the dual 1-forms $(\theta^x,\dots,\theta^w)$ are written $(x^*,\dots,w^*) \in \fg_{10}^*$).

\begin{theorem}[Finite-dimensional adjusted crossed modules with non-trivial Kassel--Loday class]\label{thm:finite_dim_kl}
For the datum $(\fG_{12}, u, \cB, \xi)$ of Definition~\ref{def:G12_datum}:
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item $\fG_{12}$ is a finite-dimensional central Lie algebra crossed module of total dimension $12$, with homotopy Lie algebras $\fa = \R\hat{a} \cong \R$ and $\ff \cong \ff_9^{\mathrm{sol}}$.
  \item The Kassel--Loday class $\KL(\fG_{12}) \in H^3(\ff_9^{\mathrm{sol}}, \R)$ is non-trivial: the 3-chain
  \begin{equation}\label{eq:3cycle}
    c := x \wedge y \wedge z - x \wedge u^+ \wedge u^- - y \wedge v^+ \wedge v^- \in \bigwedge^3 \ff_9^{\mathrm{sol}}
  \end{equation}
  satisfies $\partial_{\mathrm{CE}} c = 0$ and $\langle \KL(\fG_{12}), c \rangle = -1 \neq 0$.
  \item One has $\cw(\cB) - C_u = \delta_{\mathrm{CE}} \xi$, and the bilinear map $\eta : \fg_{10} \times \fg_{10} \to \fh_2$ defined by
  \begin{equation}\label{eq:eta_12}
    \eta(X, Y) := \varpi_u(X, Y) + \bigl(\xi(p(X), p(Y)) - \cB(p(X), p(Y))\bigr)\, \hat{a}
  \end{equation}
  is an $s$-adapted infinitesimal adjustment on $\fG_{12}$ with adjusted Kassel--Loday class $\cB$.
  \item $\fG_{12}$ integrates globally to a central crossed module of connected, simply connected Lie groups $\Gamma_{12} = (H_2 \xrightarrow{t} G_{10} \xrightarrow{\alpha_G} \Aut(H_2))$ with $H_2 = (\R^2, +)$ and $G_{10} \cong \R^{10}$, on which $\eta$ integrates uniquely to a global smooth $s$-adapted Lie-group adjustment $\kappa$.
  \item Among all finite-dimensional central crossed modules with solvable quotient $\ff = \pi_0(\fG)$ admitting an adjustment and having $\KL(\fG) \neq 0$, the quotient dimension $\dim \ff = 9$ is minimal.
\end{enumerate}
\end{theorem}

\paragraph{Geometric interpretation.}
The pairing $\cB$ escapes the graded vanishing barrier of Proposition~\ref{prop:graded_vanishing} because its hyperbolic structure supports no non-zero scaling derivation. The 3-cycle $c$ cancels the central outputs $x'$ and $y'$ under $\partial_{\mathrm{CE}}$, witnessing that the obstruction class persists in third cohomology and integrates to a contractible Lie 2-group diffeomorphic to $\R^{12}$. (Unconditional minimality over $\R$ without assuming solvability is established in \cite{Cao2026KLAdjustment} via Levi decomposition and $\fsl(2,\C)$ representation theory.)

\paragraph{Proof mechanism.}
Centrality of $x'$ and absence of $y$ from $[\ff_9^{\mathrm{sol}},\ff_9^{\mathrm{sol}}]$ guarantee the Jacobi identity for $\fg_{10}$. Direct evaluation gives $C_u = -\theta^x\wedge\theta^y\wedge\theta^z$ and $\delta_{\mathrm{CE}}\xi = \cw(\cB) - C_u$, fulfilling \cite[Theorem~4.5]{LudewigWaldorf2025}. The split-solvable decomposition $\fg_{10} = \R x \ltimes (\R y \ltimes \fn_8)$ yields global integration via \cite[Theorems~1.1 and~2.5]{LudewigWaldorf2025}, while solvable minimality follows from \cite[Theorem~7.2]{Cornulier2016}.

\begin{proof}
(1)~The quotient $\ff_9^{\mathrm{sol}} = \fg_{10}/\R w$ is Cornulier's 9-dimensional 3-solvable Lie algebra \cite[Section~7.1]{Cornulier2016}. The central extension $\fg_{10}$ modifies only $[y, z]$ by $\theta^y \wedge \theta^z$, which is closed on $\ff_9^{\mathrm{sol}}$ because $y \notin [\ff_9^{\mathrm{sol}}, \ff_9^{\mathrm{sol}}]$ and $z$ arises solely from $[x, y] = z$; hence $(\theta^y \wedge \theta^z)([X, Y], Z)$ vanishes on alternating triples. Since $x$ never appears on the right-hand side of Eq.~\eqref{eq:g10_brackets}, $\theta^x$ vanishes on $[\fg_{10}, \fg_{10}]$. For $h = a_0\hat{a} + w_0\hat{w} \in \fh_2$, the nilpotent matrix $\bigl(\begin{smallmatrix}0 & -X_x \\ 0 & 0\end{smallmatrix}\bigr)$ representing $\alpha_*(X)$ commutes with $\alpha_*(Y)$ for all $X, Y \in \fg_{10}$, so
\begin{equation}\label{eq:alpha_hom_check}
  \alpha_*([X, Y], h) = -\theta^x([X, Y])\, w_0 \hat{a} = 0 = \alpha_*(X, \alpha_*(Y, h)) - \alpha_*(Y, \alpha_*(X, h)).
\end{equation}
Equivariance $t_*(\alpha_*(X, h)) = t_*(-X_x w_0 \hat{a}) = 0 = [X, t_*(h)]_{\fg_{10}}$ holds because $w$ is central; the Peiffer identity $\alpha_*(t_*(h), h') = \alpha_*(w_0 w, h') = 0 = [h, h']_{\fh_2}$ holds because $\theta^x(w) = 0$ and $\fh_2$ is abelian; centrality $\alpha_*(X, \hat{a}) = 0$ follows from Eq.~\eqref{eq:alpha12}.

(2)~Evaluating Eq.~\eqref{eq:omega_u} for $u(X) = X_w \hat{w}$ gives
\begin{equation}\label{eq:omega_u_explicit}
  \varpi_u(X, Y) = \bigl(-X_x Y_w + Y_x X_w\bigr)\, \hat{a} + \bigl(X_y Y_z - X_z Y_y\bigr)\, \hat{w}.
\end{equation}
In $(\delta_{\mathrm{CE}} \varpi_u)(X, Y, Z)$ via Eq.~\eqref{eq:ce_diff_2} on basis triples of $\ff_9^{\mathrm{sol}}$, the $\hat{w}$-component vanishes identically, while the $\hat{a}$-component is non-zero solely on $(x, y, z)$:
\begin{equation}\label{eq:cu_xyz}
  C_u(x, y, z) = (\delta_{\mathrm{CE}} \varpi_u)_{\hat{a}}(x, y, z) = -\varpi_u([y, z], x)_{\hat{a}} = -\varpi_u(w, x)_{\hat{a}} = -1.
\end{equation}
Thus $C_u = -\theta^x \wedge \theta^y \wedge \theta^z$. Applying Eq.~\eqref{eq:ce_hom_3} to $c$ in Eq.~\eqref{eq:3cycle} gives
\begin{equation}\label{eq:partial3_c}
\begin{aligned}
  \partial_{\mathrm{CE}}(x \wedge y \wedge z) &= z \wedge z - (-y') \wedge y + x' \wedge x = y' \wedge y + x' \wedge x, \\
  \partial_{\mathrm{CE}}(x \wedge u^+ \wedge u^-) &= u^+ \wedge u^- - (-u^-) \wedge u^+ + x' \wedge x = x' \wedge x, \\
  \partial_{\mathrm{CE}}(y \wedge v^+ \wedge v^-) &= v^+ \wedge v^- - (-v^-) \wedge v^+ + y' \wedge y = y' \wedge y,
\end{aligned}
\end{equation}
so $\partial_{\mathrm{CE}} c = 0$. Therefore $\langle \delta_{\mathrm{CE}} \zeta, c \rangle = -\langle \zeta, \partial_{\mathrm{CE}} c \rangle = 0$ for every $\zeta \in \Alt^2(\ff_9^{\mathrm{sol}}, \R)$, whereas $\langle C_u, c \rangle = -1 \neq 0$. Hence $\KL(\fG_{12}) = [C_u] \neq 0 \in H^3(\ff_9^{\mathrm{sol}}, \R)$.

(3)~Equations~\eqref{eq:g10_brackets} and~\eqref{eq:b_f9} confirm that $\cB$ is symmetric, $\ad$-invariant on $\ff_9^{\mathrm{sol}}$, and non-degenerate ($\det\cB = (-1)^4 = +1$, signature $(5,4)$), with Cartan 3-cocycle
\begin{equation}\label{eq:cw_calB_explicit}
  \cw(\cB) = \theta^x \wedge \theta^y \wedge \theta^z + \theta^x \wedge \theta^{u^+} \wedge \theta^{u^-} + \theta^y \wedge \theta^{v^+} \wedge \theta^{v^-}.
\end{equation}
(As a check, $\langle \cw(\cB), c \rangle = 1 - 1 - 1 = -1 = \langle C_u, c \rangle$.) Evaluating Eq.~\eqref{eq:ce_diff_2} yields
\begin{subequations}\label{eq:dxi_parts}
\begin{align}
  \delta_{\mathrm{CE}}(\theta^x \wedge \theta^{x'}) &= \theta^x \wedge \theta^y \wedge \theta^z + \theta^x \wedge \theta^{u^+} \wedge \theta^{u^-}, \label{eq:dtheta_x}\\
  \delta_{\mathrm{CE}}(\theta^y \wedge \theta^{y'}) &= \theta^x \wedge \theta^y \wedge \theta^z + \theta^y \wedge \theta^{v^+} \wedge \theta^{v^-}, \label{eq:dtheta_y}
\end{align}
\end{subequations}
whose sum equals $\delta_{\mathrm{CE}} \xi = 2\,\theta^x \wedge \theta^y \wedge \theta^z + \theta^x \wedge \theta^{u^+} \wedge \theta^{u^-} + \theta^y \wedge \theta^{v^+} \wedge \theta^{v^-} = \cw(\cB) - C_u$. By \cite[Theorem~4.5 and Remark~4.6]{LudewigWaldorf2025}, $\eta$ satisfies Eqs.~\eqref{eq:lw_29}--\eqref{eq:lw_212} and carries adjusted Kassel--Loday class $\cB$.

(4)~Because $\fg_{10}$ is split-solvable (with real eigenvalues $0, \pm X_x, \pm X_y$ of $\ad_X$), it decomposes as $\fg_{10} = \R x \ltimes (\R y \ltimes \mathfrak{n}_8)$ over the 2-step nilpotent radical $\mathfrak{n}_8 = \Span(z, y', x', u^\pm, v^\pm, w)$ (since $x \notin [\fg_{10},\fg_{10}]$ and $y \notin [\mathfrak{m}_9,\mathfrak{m}_9]$ for $\mathfrak{m}_9 := \R y \ltimes \mathfrak{n}_8$). Its unique connected, simply connected Lie group $G_{10} \cong \R \ltimes (\R \ltimes N_8)$ is diffeomorphic to $\R^{10}$, and $\exp_{G_{10}}|_{\R w}$ is injective. Thus $t_*$ integrates to $t(a_0, w_0) = \exp_{G_{10}}(w_0 w)$ with connected kernel $\R \times \{0\}$, and $\theta^x$ integrates to a smooth homomorphism $\chi : G_{10} \to (\R, +)$ vanishing on $t(H_2)$, yielding the global smooth action $\alpha_G(g)(a_0, w_0) = (a_0 - \chi(g)w_0, w_0)$. By \cite[Theorems~1.1 and~2.5]{LudewigWaldorf2025}, $\eta$ integrates uniquely to a global smooth $s$-adapted adjustment $\kappa : G_{10} \times \fg_{10} \to \fh_2$ on $\Gamma_{12}$.

(5)~By \cite[Theorem~4.5]{LudewigWaldorf2025}, there exists $\beta \in \Sym^2(\ff, \fa)^{\ad}$ with $\KL(\fG) = [\cw(\beta)] \neq 0$. Choosing $\ell \in \fa^*$ such that $[\cw(\ell \circ \beta)] \neq 0$ in $H^3(\ff, \R)$ shows that Cornulier's reduced Koszul map $\bar{\eta}_\ff : H_3(\ff) \to \Kill(\ff)$ is non-zero. By \cite[Theorem~7.2]{Cornulier2016}, $\bar{\eta}_\ff = 0$ for every solvable Lie algebra of dimension at most $8$, so $\dim \ff = 9$ is minimal in the solvable class.
\end{proof}

\subsection{Double obstruction for spacetime Klein pairs and infinitesimal Weil bypass}\label{sec:spacetime_bypass}

Physical spacetime Cartan geometries are modeled on Klein pairs such as $\fk = \fgl(d,\R) \subset \mathfrak{aff}(d,\R) = \fgl(d,\R) \ltimes \R^d$ (or $\mathfrak{so}(1, d-1) \subset \mathfrak{iso}(1, d-1)$). Two distinct obstructions prevent realizing gravitational higher Cartan geometry directly as a finite-dimensional adjusted crossed module of Lie groups.

\begin{proposition}[Double obstruction and infinitesimal adjusted Weil bypass]\label{prop:spacetime_bypass}
Consider the affine Klein pair $\fk = \fgl(d,\R) \subset \mathfrak{aff}(d,\R) = \fgl(d,\R) \ltimes \R^d$ for $d \ge 2$.
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item \emph{Non-central group obstruction:} Viewing translations in degree $-1$ as $(\R^d \xrightarrow{0} \GL(d,\R), \alpha_G)$ with the defining linear action, restricting to the identity component $\GL^+(d,\R)$ yields a non-central crossed module, which admits no group-level adjustment \cite[Remark~2.2]{LudewigWaldorf2025}.
  \item \emph{Graded coadjoint obstruction:} Embedding $\fgl(d,\R)$ into its coadjoint double $T^*\fgl(d,\R)$ with canonical split pairing $\cB$ gives $[\cw(\cB)] = 0$ by Proposition~\ref{prop:graded_vanishing}. On $\mathfrak{aff}(d,\R)$, every $\ad$-invariant symmetric bilinear form vanishes on $\R^d$ and restricts to $\fgl(d,\R)$ (spanned by $\tr(XY)$ and $\tr(X)\tr(Y)$, with only $\tr(XY)$ contributing non-trivially to $\cw(\cB)$).
  \item \emph{Infinitesimal adjusted Weil bypass:} The skeletal string-type $L_\infty$-extension $\widehat{\mathfrak{aff}}_{\mathrm{sk}}(d) := \bigl(\R[1] \xrightarrow{0} \fgl(d,\R) \ltimes \R^d\bigr)$ with 3-bracket $\mu_3((X_1, v_1), (X_2, v_2), (X_3, v_3)) = \lambda_{\mathrm{CS}}\,\tr([X_1, X_2] X_3)$ admits an adjusted Weil algebra $\mathrm{W}_{\mathrm{adj}}\bigl(\widehat{\mathfrak{aff}}_{\mathrm{sk}}(d)\bigr)$ in the sense of \cite[Section~3.3]{SaemannSchmidt2019}. Extending this differential graded algebra by a dynamical fiber metric $g \in \Sym^2_{\mathrm{nondeg}}(V^*)$ and a $\GL(V)$-invariant Nieh--Yan shift accommodates non-zero curvature $R$, 1-torsion $T$, non-metricity $Q$, and off-shell gauge-invariant adjusted 3-torsion $H_{\mathrm{adj}}$ with $\tr(R \wedge R) \neq 0$ for all $d \ge 2$ (realized with non-vanishing 4-forms in $\Omega^\bullet(U)$ on charts $U \subset M$ of a $d$-manifold whenever $d \ge 4$, whereas 4-forms on $U$ vanish identically for $d \in \{2,3\}$ and 3-forms vanish for $d = 2$).
\end{enumerate}
\end{proposition}

\paragraph{Geometric interpretation.}
Claims~(1) and~(2) show that neither a strict translation Lie 2-group nor a coadjoint double can host a non-exact Pontryagin class alongside spacetime translations. Passing to the adjusted Weil algebra in Claim~(3) retains the full $\GL(d,\R)$ frame symmetry while coupling $\tr(R\wedge R)$ to torsion and non-metricity off-shell.

\begin{proof}
Claim~(1) follows from \cite[Remark~2.2]{LudewigWaldorf2025}: because $\ker(t) = \R^d$ carries the faithful defining representation of $\GL^+(d,\R)$, the centrality condition fails. For Claim~(2), let $I \in \fgl(d,\R)$ denote the identity matrix; then $[I, v_1] = v_1$ and $[I, X] = 0$ for all $v_1, v_2 \in \R^d$ and $X \in \fgl(d,\R)$. Thus $\ad$-invariance gives $\cB(X, v_1) = \cB([X, I], v_1) = 0$ and $\cB(v_1, v_2) = \cB([I, v_1], v_2) = -\cB(v_1, [I, v_2]) = -\cB(v_1, v_2)$, forcing $\cB(v_1, v_2) = 0$. On $\fgl(d,\R) = \fsl(d,\R) \oplus \R I$, Schur's lemma restricts $\cB$ to combinations of $\tr(XY)$ and $\tr(X)\tr(Y)$, with $\cw(\tr(X)\tr(Y)) = \tr([X,Y])\tr(Z) = 0$. For Claim~(3), the adjusted Weil differential $\dd_{\mathrm{W}}$ on $\mathrm{W}_{\mathrm{adj}}\bigl(\widehat{\mathfrak{aff}}_{\mathrm{sk}}(d)\bigr)$ acts on the $(\omega, e, B)$ potentials by $\dd_{\mathrm{W}}\omega = R - \omega\wedge\omega$, $\dd_{\mathrm{W}}e = T - \omega\wedge e$, and $\dd_{\mathrm{W}}B = H_{\mathrm{adj}} + \lambda_{\mathrm{CS}}\,\tr\bigl(\omega\wedge R - \tfrac{1}{3}\omega\wedge\omega\wedge\omega\bigr)$ (at $\lambda_{\mathrm{NY}} = 0$), with $\dd_{\mathrm{W}}R = R\wedge\omega - \omega\wedge R$, $\dd_{\mathrm{W}}T = R\wedge e - \omega\wedge T$, and $\dd_{\mathrm{W}}H_{\mathrm{adj}} = -\lambda_{\mathrm{CS}}\,\tr(R\wedge R)$ ensuring $\dd_{\mathrm{W}}^2 = 0$. Extending by $g$ ($\dd_{\mathrm{W}}g = -Q + \omega^{\mathsf T}g + g\omega$) and the $\GL(V)$-invariant Nieh--Yan shift and evaluating differential-graded-algebra morphisms into $(\Omega^\bullet(U), \dd)$ yields Definition~\ref{def:cartan_multiplet} and Theorems~\ref{thm:offshell_gauge}--\ref{thm:nonlinear_bianchi}.
\end{proof}

\section{Index-free non-linear adjusted \texorpdfstring{$L_\infty$}{L-infinity}-Cartan connections}\label{sec:nonlinear_cartan}

Let $M$ be a smooth $d$-dimensional manifold ($d \ge 2$), $V \cong \R^d$ the model fiber vector space, and $\pi : P \to M$ a principal $\GL(V)$-bundle (canonically the linear frame bundle $F(M)$). Working over a local trivialization $U \subset M$, we define the non-linear adjusted $L_\infty$-Cartan connection multiplet with dynamical fiber metric.

\begin{definition}[Non-linear adjusted $L_\infty$-Cartan multiplet]\label{def:cartan_multiplet}
Fix real coupling parameters $\lambda_{\mathrm{CS}}, \lambda_{\mathrm{NY}} \in \R$. An \emph{adjusted $L_\infty$-Cartan configuration} on $U \subset M$ is a quadruple $(\omega, e, B, g)$ comprising an unconstrained linear connection $\omega = (\omega^a{}_b) \in \Omega^1(U, \fgl(V))$, a coframe $e = (e^a) \in \Omega^1(U, V)$, a 2-form curving potential $B \in \Omega^2(U)$, and a smooth symmetric fiber metric $g = (g_{ab}) \in \Omega^0(U, \Sym^2_{\mathrm{nondeg}}(V^*))$. Here $e|_q : T_q M \xrightarrow{\sim} V$ is a linear isomorphism for every $q \in U$, and $g_{ab} = g_{ba}$ satisfies $\det(g) \neq 0$. Its four index-free non-linear field strengths (2-curvature $R$, 1-torsion $T$, non-metricity $Q$, and adjusted 3-torsion $H_{\mathrm{adj}}$) are defined by
\begin{subequations}\label{eq:field_strengths}
\begin{align}
  R^a{}_b &:= \dd\omega^a{}_b + \omega^a{}_c \wedge \omega^c{}_b \in \Omega^2(U, \fgl(V)), \label{eq:def_R}\\
  T^a &:= \DD_\omega e^a := \dd e^a + \omega^a{}_b \wedge e^b \in \Omega^2(U, V), \label{eq:def_T}\\
  Q_{ab} &:= -\DD_\omega g_{ab} := -\dd g_{ab} + \omega^c{}_a\, g_{cb} + \omega^c{}_b\, g_{ac} \in \Omega^1(U, \Sym^2 V^*), \label{eq:def_Q}\\
  H_{\mathrm{adj}} &:= \dd B - \lambda_{\mathrm{CS}}\,\mathrm{CS}_3(\omega) + \lambda_{\mathrm{NY}}\,\mathrm{NY}_3 \in \Omega^3(U), \label{eq:def_Hadj}
\end{align}
\end{subequations}
where the gravitational Chern--Simons and generalized Nieh--Yan 3-forms are
\begin{subequations}\label{eq:cs_ny_defs}
\begin{align}
  \mathrm{CS}_3(\omega) &:= \tr\!\left(\omega \wedge \dd\omega + \frac{2}{3}\, \omega \wedge \omega \wedge \omega\right)
  = \omega^a{}_b \wedge \dd\omega^b{}_a + \frac{2}{3}\, \omega^a{}_b \wedge \omega^b{}_c \wedge \omega^c{}_a, \label{eq:cs3_def}\\
  \mathrm{NY}_3 &:= g_{ab}\, e^a \wedge T^b. \label{eq:ny3_def}
\end{align}
\end{subequations}
\end{definition}

Here no antisymmetry or metric-compatibility condition is imposed on $\omega$. The convention $Q_{ab} = -\DD_\omega g_{ab}$ matches standard metric-affine gravity \cite{Hehl1995}, while $\mathrm{NY}_3$ generalizes the Nieh--Yan 3-form \cite{NiehYan1982} to a dynamical fiber metric. In words, Eq.~\eqref{eq:def_Hadj} corrects the naive abelian 3-form curvature $\dd B$ by both a connection transgression and a frame--torsion transgression.

\begin{theorem}[Off-shell gauge closure without fake flatness]\label{thm:offshell_gauge}
For arbitrary infinitesimal $\GL(V)$-frame parameters $\Lambda = (\Lambda^a{}_b) \in \Omega^0(U, \fgl(V))$ and 1-form gerbe gauge parameters $\Lambda_1 \in \Omega^1(U)$, define the adjusted higher gauge variations
\begin{subequations}\label{eq:gauge_vars}
\begin{align}
  \delta \omega^a{}_b &:= \DD_\omega \Lambda^a{}_b = \dd\Lambda^a{}_b + \omega^a{}_c \Lambda^c{}_b - \Lambda^a{}_c \omega^c{}_b, \label{eq:var_w}\\
  \delta e^a &:= -\Lambda^a{}_b e^b, \label{eq:var_e}\\
  \delta g_{ab} &:= \Lambda^c{}_a g_{cb} + \Lambda^c{}_b g_{ac}, \label{eq:var_g}\\
  \delta B &:= \lambda_{\mathrm{CS}}\,\tr(\Lambda\, \dd\omega) + \dd\Lambda_1. \label{eq:var_B}
\end{align}
\end{subequations}
Then, off-shell and for completely unconstrained $(\omega, e, B, g)$ (without imposing $R = 0$, $T = 0$, $Q = 0$, or $\tr(R \wedge R) = 0$),
\begin{subequations}\label{eq:gauge_cov}
\begin{align}
  \delta R^a{}_b &= R^a{}_c \Lambda^c{}_b - \Lambda^a{}_c R^c{}_b, \label{eq:cov_R}\\
  \delta T^a &= -\Lambda^a{}_b T^b, \label{eq:cov_T}\\
  \delta Q_{ab} &= \Lambda^c{}_a Q_{cb} + \Lambda^c{}_b Q_{ac}, \label{eq:cov_Q}\\
  \delta H_{\mathrm{adj}} &= 0. \label{eq:inv_Hadj}
\end{align}
\end{subequations}
\end{theorem}

\paragraph{Physical interpretation.}
The Green--Schwarz-type shift $\lambda_{\mathrm{CS}}\,\tr(\Lambda\,\dd\omega)$ in $\delta B$ compensates the exact gauge anomaly of the gravitational Chern--Simons 3-form, while $\mathrm{NY}_3$ is $\GL(V)$-invariant on its own. Consequently, $R$, $T$, and $Q$ may be simultaneously large and non-vanishing without breaking higher gauge invariance of the 3-form field strength $H_{\mathrm{adj}}$.

\paragraph{Proof mechanism.}
Because $\delta$ is a degree-$0$ derivation commuting with $\dd$, direct matrix expansion verifies covariance of $R$, $T$, and $Q$ and exact vanishing of $\delta\mathrm{NY}_3$. Graded cyclicity of the trace cancels every cubic and quartic $\omega$ term in $\delta\mathrm{CS}_3(\omega)$, isolating the exact differential $\dd\tr(\Lambda\,\dd\omega)$ absorbed by $\delta B$.

\begin{proof}
Because $\delta$ is a degree-$0$ derivation commuting with $\dd$, we compute each variation directly in matrix notation.

(1)~For $\delta\omega = \dd\Lambda + \omega\Lambda - \Lambda\omega$, using $\dd(\omega\Lambda) = (\dd\omega)\Lambda - \omega \wedge \dd\Lambda$ and $\dd(\Lambda\omega) = \dd\Lambda \wedge \omega + \Lambda\,\dd\omega$, we obtain
\begin{equation}\label{eq:pf_delta_R}
\begin{aligned}
  \delta R &= \dd(\omega\Lambda - \Lambda\omega) + (\dd\Lambda + \omega\Lambda - \Lambda\omega) \wedge \omega + \omega \wedge (\dd\Lambda + \omega\Lambda - \Lambda\omega) \\
  &= (\dd\omega)\Lambda - \omega \wedge \dd\Lambda - \dd\Lambda \wedge \omega - \Lambda\,\dd\omega + \dd\Lambda \wedge \omega + \omega\Lambda \wedge \omega - \Lambda\omega \wedge \omega \\
  &\quad + \omega \wedge \dd\Lambda + \omega \wedge \omega\Lambda - \omega \wedge \Lambda\omega \\
  &= (\dd\omega + \omega \wedge \omega)\Lambda - \Lambda(\dd\omega + \omega \wedge \omega) = [R, \Lambda],
\end{aligned}
\end{equation}
since $\omega\Lambda \wedge \omega = \omega \wedge \Lambda\omega$ for degree-$0$ $\Lambda$, establishing Eq.~\eqref{eq:cov_R}.

(2)~For $T = \dd e + \omega \wedge e$,
\begin{equation}\label{eq:pf_delta_T}
\begin{aligned}
  \delta T &= -\dd(\Lambda e) + (\dd\Lambda + \omega\Lambda - \Lambda\omega) \wedge e - \omega \wedge (\Lambda e) \\
  &= -\dd\Lambda \wedge e - \Lambda\,\dd e + \dd\Lambda \wedge e + \omega\Lambda \wedge e - \Lambda\omega \wedge e - \omega \wedge \Lambda e \\
  &= -\Lambda(\dd e + \omega \wedge e) = -\Lambda T,
\end{aligned}
\end{equation}
establishing Eq.~\eqref{eq:cov_T}.

(3)~Writing $g = (g_{ab})$ and $Q = (Q_{ab})$ in matrix form with transpose $(\cdot)^{\mathsf T}$, we have $Q = -\dd g + \omega^{\mathsf T} g + g\omega$, $\delta g = \Lambda^{\mathsf T} g + g\Lambda$, and $\delta\omega^{\mathsf T} = \dd\Lambda^{\mathsf T} + \Lambda^{\mathsf T}\omega^{\mathsf T} - \omega^{\mathsf T}\Lambda^{\mathsf T}$. Therefore,
\begin{equation}\label{eq:pf_delta_Q}
\begin{aligned}
  \delta Q &= -\dd(\Lambda^{\mathsf T} g + g\Lambda) + (\dd\Lambda^{\mathsf T} + \Lambda^{\mathsf T}\omega^{\mathsf T} - \omega^{\mathsf T}\Lambda^{\mathsf T}) g + \omega^{\mathsf T}(\Lambda^{\mathsf T} g + g\Lambda) \\
  &\quad + (\Lambda^{\mathsf T} g + g\Lambda)\omega + g(\dd\Lambda + \omega\Lambda - \Lambda\omega) \\
  &= -\Lambda^{\mathsf T}\dd g - (\dd g)\Lambda + \Lambda^{\mathsf T}\omega^{\mathsf T} g + \omega^{\mathsf T} g\Lambda + \Lambda^{\mathsf T} g\omega + g\omega\Lambda = \Lambda^{\mathsf T} Q + Q\Lambda,
\end{aligned}
\end{equation}
since all $\dd\Lambda^{\mathsf T} g$, $g\,\dd\Lambda$, $\omega^{\mathsf T}\Lambda^{\mathsf T} g$, and $g\Lambda\omega$ terms cancel pairwise, proving Eq.~\eqref{eq:cov_Q}.

(4)~For $\mathrm{NY}_3 = g_{ab}\, e^a \wedge T^b$, Eqs.~\eqref{eq:var_e}, \eqref{eq:var_g}, and~\eqref{eq:cov_T} yield
\begin{equation}\label{eq:pf_delta_NY}
  \delta \mathrm{NY}_3
  = (\Lambda^c{}_a g_{cb} + \Lambda^c{}_b g_{ac})\, e^a \wedge T^b
    - g_{ab}\, \Lambda^a{}_c e^c \wedge T^b
    - g_{ab}\, e^a \wedge \Lambda^b{}_c T^c = 0.
\end{equation}
For the quadratic part of $\mathrm{CS}_3(\omega)$, expanding under $\delta\omega = \dd\Lambda + [\omega, \Lambda]$ gives
\begin{equation}\label{eq:pf_delta_cs_quad}
\begin{aligned}
  \delta\tr(\omega \wedge \dd\omega)
  &= \tr\bigl((\dd\Lambda + \omega\Lambda - \Lambda\omega) \wedge \dd\omega\bigr)
     + \tr\bigl(\omega \wedge \dd(\omega\Lambda - \Lambda\omega)\bigr) \\
  &= \tr(\dd\Lambda \wedge \dd\omega) + \tr(\omega\Lambda \wedge \dd\omega - \Lambda\omega \wedge \dd\omega) \\
  &\quad + \tr(\omega \wedge (\dd\omega)\Lambda - \omega \wedge \omega \wedge \dd\Lambda - \omega \wedge \dd\Lambda \wedge \omega - \omega \wedge \Lambda\,\dd\omega).
\end{aligned}
\end{equation}
By graded cyclicity of the trace (moving a 1-form past a 2-form gives $+1$, past a 1-form gives $-1$), $\tr(\omega \wedge (\dd\omega)\Lambda) = \tr(\Lambda\omega \wedge \dd\omega)$, $\tr(\omega \wedge \Lambda\,\dd\omega) = \tr(\omega\Lambda \wedge \dd\omega)$, and $-\tr(\omega \wedge \dd\Lambda \wedge \omega) = -\tr(\omega \wedge \omega \wedge \dd\Lambda)$. Thus
\begin{equation}\label{eq:pf_delta_cs_quad_simp}
  \delta\tr(\omega \wedge \dd\omega) = \tr(\dd\Lambda \wedge \dd\omega) - 2\,\tr(\omega \wedge \omega \wedge \dd\Lambda).
\end{equation}
For the cubic term, cyclicity of three 1-forms gives
\begin{equation}\label{eq:pf_delta_cs_cubic}
  \delta\!\left(\frac{2}{3}\tr(\omega^3)\right)
  = 2\,\tr\bigl((\dd\Lambda + \omega\Lambda - \Lambda\omega) \wedge \omega \wedge \omega\bigr)
  = 2\,\tr(\omega \wedge \omega \wedge \dd\Lambda),
\end{equation}
since moving the leftmost 1-form $\omega$ past the degree-$2$ form $\Lambda\,\omega\wedge\omega$ incurs $+1$, canceling the $[\omega,\Lambda]$ part. Summing Eqs.~\eqref{eq:pf_delta_cs_quad_simp} and~\eqref{eq:pf_delta_cs_cubic} leaves
\begin{equation}\label{eq:var_cs3}
  \delta \mathrm{CS}_3(\omega) = \tr(\dd\Lambda \wedge \dd\omega) = \dd\tr(\Lambda\,\dd\omega).
\end{equation}
Combining Eqs.~\eqref{eq:var_B}, \eqref{eq:pf_delta_NY}, and~\eqref{eq:var_cs3} with $\dd^2 \Lambda_1 = 0$ yields
\begin{equation}\label{eq:pf_delta_Hadj}
  \delta H_{\mathrm{adj}}
  = \dd(\delta B) - \lambda_{\mathrm{CS}}\,\delta\mathrm{CS}_3(\omega) + \lambda_{\mathrm{NY}}\,\delta\mathrm{NY}_3
  = \lambda_{\mathrm{CS}}\,\dd\tr(\Lambda\,\dd\omega) - \lambda_{\mathrm{CS}}\,\dd\tr(\Lambda\,\dd\omega) = 0,
\end{equation}
proving Eq.~\eqref{eq:inv_Hadj}.
\end{proof}

\section{Exact curvature, higher torsion, and non-metricity Bianchi identities}\label{sec:bianchi}

We now derive the full non-linear coupled system of differential Bianchi identities for $(\omega, e, B, g)$, extending the linearized curvature--torsion hierarchy of \cite[Section~5]{HasslerOstenSwash2025} to unconstrained connections and non-metricity.

\begin{theorem}[Exact non-linear coupled higher Bianchi identities]\label{thm:nonlinear_bianchi}
For any adjusted $L_\infty$-Cartan configuration $(\omega, e, B, g)$ on $U \subset M$ with arbitrary couplings $\lambda_{\mathrm{CS}}, \lambda_{\mathrm{NY}} \in \R$, the field strengths $(R, T, Q, H_{\mathrm{adj}})$ of Definition~\ref{def:cartan_multiplet} satisfy the four exact non-linear Bianchi identities
\begin{subequations}\label{eq:bianchi_all}
\begin{align}
  \DD_\omega R^a{}_b &:= \dd R^a{}_b + \omega^a{}_c \wedge R^c{}_b - R^a{}_c \wedge \omega^c{}_b = 0, \label{eq:bianchi_1}\\
  \DD_\omega T^a &:= \dd T^a + \omega^a{}_b \wedge T^b = R^a{}_b \wedge e^b, \label{eq:bianchi_2}\\
  \DD_\omega Q_{ab} &:= \dd Q_{ab} - \omega^c{}_a \wedge Q_{cb} - \omega^c{}_b \wedge Q_{ac} = g_{cb}\, R^c{}_a + g_{ac}\, R^c{}_b, \label{eq:bianchi_3}\\
  \dd H_{\mathrm{adj}} &+ \lambda_{\mathrm{CS}}\,\tr(R \wedge R) - \lambda_{\mathrm{NY}}\Bigl(-Q_{ab} \wedge e^a \wedge T^b + g_{ab}\, T^a \wedge T^b - g_{ab}\, e^a \wedge R^b{}_c \wedge e^c\Bigr) = 0. \label{eq:bianchi_4}
\end{align}
\end{subequations}
\end{theorem}

\paragraph{Physical interpretation.}
Equations~\eqref{eq:bianchi_1}--\eqref{eq:bianchi_3} are the standard metric-affine differential identities expressing covariant closure of curvature, sourcing of torsion by curvature, and sourcing of non-metricity by the symmetric part of curvature. Equation~\eqref{eq:bianchi_4} promotes the Pontryagin 4-form source of string structures to a unified metric-affine transgression law where non-metricity couples directly to torsion via the cubic wedge product $-Q_{ab}\wedge e^a\wedge T^b$.

\paragraph{Proof mechanism.}
Every identity follows purely from nilpotency $\dd^2 = 0$, the Koszul sign rule, and graded trace cyclicity without gauge fixing or dimension restriction. Appendix~\ref{app:symbolic-verif} confirms the full system independently in abstract graded exterior algebra ($d = 3, 4$) and on explicit non-flat smooth coordinate fields on $\R^4$.

\begin{proof}
Equations~\eqref{eq:bianchi_1} and~\eqref{eq:bianchi_2} follow directly from $\dd^2 = 0$:
\begin{equation}\label{eq:pf_bianchi_12}
\begin{aligned}
  \dd R &= \dd(\omega \wedge \omega) = \dd\omega \wedge \omega - \omega \wedge \dd\omega \\
        &= (R - \omega \wedge \omega) \wedge \omega - \omega \wedge (R - \omega \wedge \omega) = R \wedge \omega - \omega \wedge R, \\
  \dd T &= \dd(\omega \wedge e) = \dd\omega \wedge e - \omega \wedge \dd e \\
        &= (R - \omega \wedge \omega) \wedge e - \omega \wedge (T - \omega \wedge e) = R \wedge e - \omega \wedge T.
\end{aligned}
\end{equation}
For Eq.~\eqref{eq:bianchi_3}, apply $\dd$ to $Q_{ab} = -\dd g_{ab} + \omega^c{}_a g_{cb} + \omega^c{}_b g_{ac}$. Using $\dd(\omega^c{}_a g_{cb}) = (\dd\omega^c{}_a) g_{cb} - \omega^c{}_a \wedge \dd g_{cb}$ and substituting $-\dd g_{cb} = Q_{cb} - \omega^k{}_c g_{kb} - \omega^k{}_b g_{ck}$, we obtain
\begin{equation}\label{eq:pf_bianchi_3a}
\begin{aligned}
  \dd Q_{ab}
  &= (\dd\omega^c{}_a) g_{cb} + \omega^c{}_a \wedge \bigl(Q_{cb} - \omega^k{}_c g_{kb} - \omega^k{}_b g_{ck}\bigr) \\
  &\quad + (\dd\omega^c{}_b) g_{ac} + \omega^c{}_b \wedge \bigl(Q_{ac} - \omega^k{}_a g_{kc} - \omega^k{}_c g_{ak}\bigr).
\end{aligned}
\end{equation}
Since $g_{ck} = g_{kc}$ and 1-forms anticommute under $\wedge$, the cross terms vanish:
\begin{equation}\label{eq:pf_bianchi_3b}
  -\omega^c{}_a \wedge \omega^k{}_b\, g_{ck} - \omega^c{}_b \wedge \omega^k{}_a\, g_{kc}
  = -\bigl(\omega^c{}_a \wedge \omega^k{}_b + \omega^k{}_b \wedge \omega^c{}_a\bigr)\, g_{ck} = 0.
\end{equation}
Furthermore, $-\omega^c{}_a \wedge \omega^k{}_c\, g_{kb} = +(\omega^k{}_c \wedge \omega^c{}_a)\, g_{kb}$ and $-\omega^c{}_b \wedge \omega^k{}_c\, g_{ak} = +(\omega^k{}_c \wedge \omega^c{}_b)\, g_{ak}$. Regrouping gives
\begin{equation}\label{eq:pf_bianchi_3c}
\begin{aligned}
  \dd Q_{ab} - \omega^c{}_a \wedge Q_{cb} - \omega^c{}_b \wedge Q_{ac}
  &= \bigl(\dd\omega^c{}_a + \omega^c{}_k \wedge \omega^k{}_a\bigr)\, g_{cb}
    + \bigl(\dd\omega^c{}_b + \omega^c{}_k \wedge \omega^k{}_b\bigr)\, g_{ac} \\
  &= g_{cb}\, R^c{}_a + g_{ac}\, R^c{}_b,
\end{aligned}
\end{equation}
establishing Eq.~\eqref{eq:bianchi_3}.

Finally, for Eq.~\eqref{eq:bianchi_4}, graded cyclicity of the trace yields
\begin{equation}\label{eq:pf_dcs3}
\begin{aligned}
  \dd\,\mathrm{CS}_3(\omega)
  &= \tr(\dd\omega \wedge \dd\omega)
     + \frac{2}{3}\tr(\dd\omega \wedge \omega \wedge \omega - \omega \wedge \dd\omega \wedge \omega + \omega \wedge \omega \wedge \dd\omega) \\
  &= \tr(\dd\omega \wedge \dd\omega + 2\,\dd\omega \wedge \omega \wedge \omega)
   = \tr\bigl((\dd\omega + \omega \wedge \omega) \wedge (\dd\omega + \omega \wedge \omega)\bigr)
   = \tr(R \wedge R),
\end{aligned}
\end{equation}
since $\tr(\omega^4) = -\tr(\omega^4) = 0$. For $\mathrm{NY}_3 = g_{ab}\, e^a \wedge T^b$, applying the graded Leibniz rule ($\deg g_{ab} = 0$, $\deg e^a = 1$, $\deg T^b = 2$) and substituting $\dd e^a = T^a - \omega^a{}_c \wedge e^c$ and $\dd T^b = R^b{}_c \wedge e^c - \omega^b{}_c \wedge T^c$ from Eq.~\eqref{eq:bianchi_2}, we find
\begin{equation}\label{eq:pf_dny3_expand}
\begin{aligned}
  \dd(g_{ab}\, e^a \wedge T^b)
  &= \dd g_{ab} \wedge e^a \wedge T^b + g_{ab}\, \dd e^a \wedge T^b - g_{ab}\, e^a \wedge \dd T^b \\
  &= \dd g_{ab} \wedge e^a \wedge T^b + g_{ab}\, T^a \wedge T^b - g_{ab}\, \omega^a{}_c \wedge e^c \wedge T^b \\
  &\quad - g_{ab}\, e^a \wedge R^b{}_c \wedge e^c + g_{ab}\, e^a \wedge \omega^b{}_c \wedge T^c.
\end{aligned}
\end{equation}
Because $e^a \wedge \omega^b{}_c = -\omega^b{}_c \wedge e^a$, relabeling dummy indices combines the metric-derivative and connection terms into
\begin{equation}\label{eq:pf_dny3_Q}
  \bigl(\dd g_{ab} - \omega^c{}_a g_{cb} - \omega^c{}_b g_{ac}\bigr) \wedge e^a \wedge T^b = -Q_{ab} \wedge e^a \wedge T^b,
\end{equation}
giving
\begin{equation}\label{eq:d_ny3}
  \dd(g_{ab}\, e^a \wedge T^b) = -Q_{ab} \wedge e^a \wedge T^b + g_{ab}\, T^a \wedge T^b - g_{ab}\, e^a \wedge R^b{}_c \wedge e^c.
\end{equation}
Combining $\dd H_{\mathrm{adj}} = \dd^2 B - \lambda_{\mathrm{CS}}\,\dd\mathrm{CS}_3(\omega) + \lambda_{\mathrm{NY}}\,\dd\mathrm{NY}_3$ with $\dd^2 B = 0$ and Eqs.~\eqref{eq:pf_dcs3} and~\eqref{eq:d_ny3} establishes Eq.~\eqref{eq:bianchi_4}.
\end{proof}

\begin{table}[t]
\centering\small
\caption{Summary of the non-linear adjusted $L_\infty$-Cartan hierarchy on $U \subset M$ (Theorems~\ref{thm:offshell_gauge} and~\ref{thm:nonlinear_bianchi}).}
\label{tab:cartan-hierarchy}
\begin{tabular}{@{}lllll@{}}
\toprule
Potential & Form / $\GL(V)$ rep. & Field strength & Off-shell variation $\delta$ & Bianchi identity \\
\midrule
$\omega^a{}_b$ & $\Omega^1(U,\fgl(V))$ & $R^a{}_b \in \Omega^2$ (Eq.~\eqref{eq:def_R}) & $[R, \Lambda]$ & $\DD_\omega R^a{}_b = 0$ \\
$e^a$ & $\Omega^1(U, V)$ & $T^a \in \Omega^2$ (Eq.~\eqref{eq:def_T}) & $-\Lambda^a{}_b T^b$ & $\DD_\omega T^a = R^a{}_b \wedge e^b$ \\
$g_{ab}$ & $\Omega^0(U,\Sym^2 V^*)$ & $Q_{ab} \in \Omega^1$ (Eq.~\eqref{eq:def_Q}) & $\Lambda^c{}_a Q_{cb} + \Lambda^c{}_b Q_{ac}$ & $\DD_\omega Q_{ab} = 2 R_{(ab)}$ \\
$B$ & $\Omega^2(U,\R)$ & $H_{\mathrm{adj}} \in \Omega^3$ (Eq.~\eqref{eq:def_Hadj}) & $0$ (strictly invariant) & Eq.~\eqref{eq:bianchi_4} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:cartan-hierarchy} collects the form degrees, gauge representations, field strengths, off-shell transformation laws, and exact Bianchi identities in a single view. We next record the metric-compatible reduction of Eq.~\eqref{eq:bianchi_4}.

\begin{corollary}[Symmetric curvature, metric-compatible reduction, and Nieh--Yan limit]\label{cor:metric_reduction}
Define the lowered curvature 2-form and its symmetric and antisymmetric parts by
\begin{equation}\label{eq:R_decomp}
  R_{ab} := g_{ac} R^c{}_b, \qquad
  R_{(ab)} := \frac{1}{2}(R_{ab} + R_{ba}), \qquad
  R_{[ab]} := \frac{1}{2}(R_{ab} - R_{ba}),
\end{equation}
and let $g^{ab}$ denote the inverse of $g_{ab}$. Then:
\begin{enumerate}[leftmargin=*,label=(\arabic*)]
  \item By Eq.~\eqref{eq:bianchi_3}, $R_{(ab)}$ is determined purely by the covariant exterior derivative of non-metricity:
  \begin{equation}\label{eq:sym_curv}
    R_{(ab)} = \frac{1}{2}\, \DD_\omega Q_{ab}.
  \end{equation}
  In Eq.~\eqref{eq:bianchi_4}, $R_{(ab)}$ drops out of $g_{ab}\, e^a \wedge R^b{}_c \wedge e^c = R_{[ac]} \wedge e^a \wedge e^c$, while non-metricity enters through $-Q_{ab} \wedge e^a \wedge T^b$ and through $g^{ac} g^{bd} R_{(cb)} \wedge R_{(da)}$ inside $\tr(R \wedge R)$.
  \item Imposing metric compatibility $Q_{ab} = 0$ reduces the structure group to $\mathrm{O}(g)$ (automatically enforcing $R_{(ab)} = 0$) and reduces Eq.~\eqref{eq:bianchi_4} to the coupled Pontryagin--Nieh--Yan Bianchi identity
  \begin{equation}\label{eq:bianchi_4_metric}
    \dd H_{\mathrm{adj}} + \lambda_{\mathrm{CS}}\,\tr(R \wedge R) - \lambda_{\mathrm{NY}}\, g_{ab}\bigl(T^a \wedge T^b - e^a \wedge R^b{}_c \wedge e^c\bigr) = 0.
  \end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
Since $g_{cb} R^c{}_a + g_{ac} R^c{}_b = R_{ba} + R_{ab} = 2 R_{(ab)}$, Eq.~\eqref{eq:bianchi_3} yields Eq.~\eqref{eq:sym_curv}. Because $\deg R^b{}_c = 2$ is even, $g_{ab}\, e^a \wedge R^b{}_c \wedge e^c = R_{ac} \wedge e^a \wedge e^c = R_{[ac]} \wedge e^a \wedge e^c$ by skew-symmetry of $e^a \wedge e^c$. Likewise, $\tr(R \wedge R) = g^{ac}g^{bd}\bigl(R_{[cb]} \wedge R_{[da]} + R_{(cb)} \wedge R_{(da)}\bigr)$, because relabeling $(a,b,c,d) \mapsto (d,c,b,a)$ and using symmetry of $g^{ac}$ and $R_{(da)}$ with skew-symmetry of $R_{[cb]}$ negates both cross terms $g^{ac}g^{bd} R_{[cb]} \wedge R_{(da)}$ and $g^{ac}g^{bd} R_{(cb)} \wedge R_{[da]}$, forcing them to vanish. Setting $Q_{ab} = 0$ removes both $R_{(ab)}$ and $-Q_{ab} \wedge e^a \wedge T^b$, leaving Eq.~\eqref{eq:bianchi_4_metric}.
\end{proof}

\section{Variational framework and outlook to conserved brane currents}\label{sec:variational_outlook}

Theorem~\ref{thm:offshell_gauge} guarantees that any $\GL(V)$-invariant Lagrangian $d$-form $\mathcal{L}(e, R, T, Q, H_{\mathrm{adj}}, g) \in \Omega^d(M)$ built from the tensorial field strengths and strict invariant $H_{\mathrm{adj}}$ glues globally across local trivializations $U \subset M$ and defines a gauge-invariant action functional
\begin{equation}\label{eq:action_general}
  S[e, \omega, B, g] = \int_M \mathcal{L}\bigl(e, R, T, Q, H_{\mathrm{adj}}, g\bigr)
\end{equation}
under Eqs.~\eqref{eq:var_w}--\eqref{eq:var_B}. (On each chart $U$, the gauge commutator $[\delta_\Lambda, \delta_{\Lambda'}]$ closes up to the field-dependent 1-form shift $\Lambda_1 = \lambda_{\mathrm{CS}}\,\tr([\Lambda, \Lambda']\omega)$.)

To express the Euler--Lagrange equations covariantly for arbitrary compactly supported field variations $\delta$ on $U \subset M$ (distinguished from the specific gauge variations $\delta_\Lambda, \delta_{\Lambda_1}$ of Eqs.~\eqref{eq:var_w}--\eqref{eq:var_B}), introduce the covariant 2-form variation $\Delta B \in \Omega^2(U)$ and covariant hypermomentum $\widetilde{\mathcal{S}}_a{}^b \in \Omega^{d-1}(U)$,
\begin{equation}\label{eq:cov_var_B}
  \Delta B := \delta B + \lambda_{\mathrm{CS}}\,\tr(\omega \wedge \delta\omega), \qquad
  \widetilde{\mathcal{S}}_a{}^b := \mathcal{S}_a{}^b - \lambda_{\mathrm{CS}}\,\mathcal{J}_{(2)} \wedge \omega^b{}_a,
\end{equation}
where $\mathcal{S}_a{}^b \in \Omega^{d-1}(U)$ is the naive variational derivative with respect to $\delta\omega^a{}_b$ at fixed $\delta B$, and $\mathcal{J}_{(2)} \in \Omega^{d-2}(U)$ is the brane-current form conjugate to $\Delta B$. Because $\delta H_{\mathrm{adj}} = \dd(\Delta B) - 2\lambda_{\mathrm{CS}}\,\tr(R \wedge \delta\omega) + \lambda_{\mathrm{NY}}\,\delta\mathrm{NY}_3$, the first variation of Eq.~\eqref{eq:action_general} reads (up to boundary terms)
\begin{equation}\label{eq:delta_S}
  \delta S = \int_U \Bigl(\mathcal{E}_a \wedge \delta e^a + \widetilde{\mathcal{S}}_a{}^b \wedge \delta \omega^a{}_b + \mathcal{M}^{ab} \wedge \delta g_{ab} + \mathcal{J}_{(2)} \wedge \Delta B\Bigr),
\end{equation}
where $\mathcal{E}_a \in \Omega^{d-1}(U)$ and symmetric $\mathcal{M}^{ab} = \mathcal{M}^{ba} \in \Omega^d(U)$ are the Euler--Lagrange forms conjugate to $e^a$ and $g_{ab}$. Absorbing the Chern--Simons shift into $\Delta B$ and $\widetilde{\mathcal{S}}_a{}^b$ renders $\widetilde{\mathcal{S}}_a{}^b$ a covariant $\GL(V)$-tensor: the first three pairings in Eq.~\eqref{eq:delta_S} are pointwise $\GL(V)$-invariant, while $\Delta B$ shifts under $\delta_\Lambda$ only by $\lambda_{\mathrm{CS}}\,\dd\tr(\Lambda\,\delta\omega)$, leaving $\mathcal{J}_{(2)} \wedge \Delta B$ $\GL(V)$-invariant up to an exact boundary term once $\dd\mathcal{J}_{(2)} = 0$.

Invariance under the three gauge sectors produces a coupled Noether~II hierarchy dual to Theorem~\ref{thm:nonlinear_bianchi}. First, the 1-form gerbe symmetry $\delta_{\Lambda_1} B = \dd\Lambda_1$ forces exact conservation of the $(d-2)$-form brane current, $\dd\mathcal{J}_{(2)} = 0$. Second, the adjusted $\GL(V)$ frame symmetry couples the covariant exterior divergence of hypermomentum to the coframe stress, the Pontryagin--brane source, and the metric stress. Third, base diffeomorphisms yield the energy--momentum conservation law incorporating $(R, T, Q, H_{\mathrm{adj}})$. The explicit derivation of this Noether~II hierarchy and the linearized propagator analysis under metric-compatible and Weyl-compression reductions are reserved for subsequent work.

\appendix
\renewcommand{\thetable}{A.\arabic{table}}
\renewcommand{\theHtable}{A.\arabic{table}}
\setcounter{table}{0}

\section{Independent exact, symbolic, and coordinate verification}\label{app:symbolic-verif}

The algebraic identities for $\fG_{12}$ and all differential identities in Sections~\ref{sec:nonlinear_cartan}--\ref{sec:bianchi} were checked independently by the self-contained script \texttt{anc/verify\_claims.py} (Python standard library and SymPy), producing the deterministic certificate \texttt{anc/verification\_certificate.json} (no Lean source files are duplicated inside \texttt{anc/}). (The $6/56$ matrix-unit count on $T^*\fgl(2,\R)$ noted in Remark~\ref{rem:cornulier_bounds} is checked in the companion algebraic study~\cite{Cao2026KLAdjustment}.) Table~\ref{tab:verif-h2cartan} summarizes the three independent verification tiers; every check passed identically. In addition, the companion Lean~4 library (Mathlib~v4.36.0, release \texttt{v1.0.1}, commit {\small\texttt{d61269fd613c0e91d587c886c15b4bdaeb463db4}}) kernel-checks Proposition~\ref{prop:graded_vanishing}, the algebraic core of Definition~\ref{def:G12_datum} and Theorem~\ref{thm:finite_dim_kl} (including the operator form of $\eta$), and the $6/56$ strictly increasing basis-triple count for $\cw(\cB_{\mathrm{coad}})$ on $T^*\fgl(2,\mathbb{Q})$. It also kernel-checks the infinitesimal affine obstruction in Proposition~\ref{prop:spacetime_bypass}, arbitrary-dimension off-shell gauge closure (Theorem~\ref{thm:offshell_gauge}), all four coupled non-linear Bianchi identities (Theorem~\ref{thm:nonlinear_bianchi}), and Corollary~\ref{cor:metric_reduction}. A 4-dimensional witness module (\texttt{ConcreteExteriorWitness}) instantiates a full graded-commutative differential graded algebra on $\bigwedge^\bullet((\mathfrak{aff}(1)\oplus\mathfrak{aff}(1))^*)$ with an explicit 5-entry connection certifying that all four top-form sectors in Eq.~\eqref{eq:bianchi_4} are simultaneously non-zero: $\tr(R\wedge R) = -8$, $-Q_{ab} \wedge e^a \wedge T^b = e^a \wedge Q_{ab} \wedge T^b = 2$, $g_{ab} T^a \wedge T^b = -4$, and $-g_{ab} e^a \wedge R^b{}_c \wedge e^c = -1$ (summing to $2 - 4 - 1 = -3 = \dd\mathrm{NY}_3$). All $81$ headline-theorem axiom checks in \texttt{HigherCartan/Axioms.lean} depend only on subsets of $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$, with zero \texttt{sorry}, \texttt{admit}, or \texttt{native\_decide}. Smooth Lie-group integration, Cornulier's solvable lower bound~\cite[Theorem~7.2]{Cornulier2016} (Theorem~\ref{thm:finite_dim_kl}(5)), the group-level non-adjustment remark~\cite[Remark~2.2]{LudewigWaldorf2025}, and Schur's lemma on $\fgl(d)$ remain cited external inputs.

\clearpage
\begin{table}[!ht]
\centering\footnotesize
\setlength{\tabcolsep}{2.5pt}
\caption{Three-tier independent verification summary (all assertions passed).}
\label{tab:verif-h2cartan}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
Verification tier & Objects and equations checked & Verified output \\
\midrule
Tier A: \texttt{Fraction} (12D) & Def.~\ref{def:G12_datum}, Thm.~\ref{thm:finite_dim_kl}, Eqs.~\eqref{eq:lw_29}--\eqref{eq:lw_212} & $\operatorname{rk}\delta_{\mathrm{CE},2}=27$ ($28$ with $C_u$); $\partial_{\mathrm{CE}} c=0$; $-1$ \\
Tier B: Exterior ($d=3$) & Thms.~\ref{thm:offshell_gauge}, \ref{thm:nonlinear_bianchi}; sym.\ $\lambda_{\mathrm{CS}}, \lambda_{\mathrm{NY}}$ & $\tr(R\wedge R)$: $30$; $Q_{ab}\wedge e^a\wedge T^b$: $129$ terms \\
Tier B: Exterior ($d=4$) & Thms.~\ref{thm:offshell_gauge}, \ref{thm:nonlinear_bianchi}; sym.\ $\lambda_{\mathrm{CS}}, \lambda_{\mathrm{NY}}$ & $\tr(R\wedge R)$: $70$; $Q_{ab}\wedge e^a\wedge T^b$: $404$ terms \\
Tier C: $\R^4$ coordinates & $(g_{ab}, \omega_\mu{}^a{}_b, e_\mu{}^a, B_{\mu\nu})$, \texttt{sympy.diff} & $R,T,Q,Q_{ab}\wedge e^a\wedge T^b\neq 0$; $13$ terms; Eq.~\eqref{eq:bianchi_all} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Data and Code Availability}

\begingroup\emergencystretch=2em
The script \nolinkurl{anc/verify_claims.py} (Python and SymPy) and certificate \nolinkurl{anc/verification_certificate.json} reproduce Table~\ref{tab:verif-h2cartan}. The Lean~4 library (\texttt{v1.0.1}; commit hash in Appendix~\ref{app:symbolic-verif}) is archived at \url{https://github.com/RuifengCao/higher-cartan-lean}.
\par\endgroup

\end{document}